\documentclass[11pt]{article}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
\fi
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,longtable,array,calc}
\usepackage[margin=0.85in]{geometry}
\usepackage[hidelinks]{hyperref}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\title{When the ZD-rand test is admissible under independent and identically distributed sampling}
\author{Zackary Loevseth}
\date{26 December 2026}
\begin{document}
\maketitle
\begin{abstract}\normalsize
We study admissibility of the ZD-rand mean test of Orabona at a fixed level $0<\alpha<1$, on the half-line $[-a,\infty)$ with $a>0$, in the model of i.i.d. observations with finite first moment. The test is admissible precisely for $1\le n\le4$. In that range, even power comparison at one fixed positive mean forces pointwise equality of the symmetrized test with ZD-rand. For $n\ge5$ we construct a symmetric test that improves rejection probability pointwise, strictly on an open set, while retaining level at most $\alpha$ under every i.i.d. law with nonpositive mean. An exact rational example at $n=5$ gives gain $3/51200$ for a particular positive-mean law. A distinct-marginal independent null witness violates level for that improvement, showing why the i.i.d. restriction matters. The argument combines a rare-atom cost separation for up to three companions and a paired-product construction from four companions onward.
\end{abstract}
\section{Model, question and
conclusion}\label{model-question-and-conclusion}

Fix a positive integer \(n\), \(a>0\), and \(0<\alpha<1\). A law is
supported on \([-a,\infty)\) and has finite first absolute moment. The
sample is i.i.d. with that law. A randomized test is represented by a
measurable rejection probability \(\phi:[-a,\infty)^n\to[0,1]\). Level
\(\alpha\) means \(E_{F^n}\phi\le\alpha\) for every mean-zero law \(F\).
A valid test dominates another if its power is at least as large for
every positive-mean law and strictly larger for some such law.
Admissibility means no valid dominating test exists. Both comparisons
use product laws with a \textbf{common marginal}.

For a sample \(x\), let \(M=\max_j x_j\),
\(P_i(t)=\prod_{j\ne i}(1+t x_j)\), and \(\lambda=\alpha^{-1}-1\).
Define
\[b_i=\min\left(\int_0^{1/a}P_i(t)\,dt,\ \lambda\int_{-1/M}^0P_i(t)\,dt\right),\]
where the second argument is infinity when \(M\le0\). The ZD-rand
rejection probability is \(\psi(x)=\min(1,\alpha(1+\sum_i x_i b_i))\).
This is the full-maximum representation of the capped leave-one-out test
in Francesco Orabona, \emph{Leave-One-Out Testing by Betting} {[}1,
equations (12)--(13), (17) and Proposition 8{]}. Its question concerning
i.i.d. admissibility appears immediately after Theorem 11 and in Section
10 (p.~15).

\textbf{Theorem.} For every \(a>0\) and \(0<\alpha<1\), ZD-rand is
admissible in the above i.i.d. model if and only if \(1\le n\le4\). For
\(n\le4\), even matching or exceeding its power at every law of any one
fixed positive mean, subject to the stated level constraint, forces the
permutation average of the competitor to equal ZD-rand pointwise. For
\(n\ge5\), a symmetric test has at least its rejection probability
everywhere, strictly more on a nonempty open set, and level at most
\(\alpha\) for every i.i.d. law of nonpositive mean. At every prescribed
positive mean some law gains power. The all-zero law attains level
\(\alpha\) for both tests. The dichotomy also holds if the null is defined by
nonpositive rather than zero means: the level bound for ZD-rand and
the improvement holds on the larger null, and the small-sample
uniqueness proof uses only the mean-zero constraint. Pointwise equality
is literal, since finite-support i.i.d. laws in the model can assign
positive mass to an individual tuple.

Orabona's exact source theorem allows independent observations with
different marginal laws. The new improvement does not claim validity for
that larger class. We adapt the source's binomial threshold and
rare-atom ideas (Lemmas 4, 17, 20 and Theorem 11) and use the
distinction between uncapped leave-one-out wealth and its clipped
rejection probability. The additional steps are the separation of
low-cost sample patterns with up to three companions, and the
paired-product construction beginning at four companions.

\section{1. Two expressions and their
difference}\label{two-expressions-and-their-difference}

Divide observations by \(a\), changing the integration variable to
\(at\). Each bet is divided by \(a\) relative to the normalized formula
and its product with the corresponding observation stays unchanged. It
suffices to work with \(a=1\). Write \(\lambda=\alpha^{-1}-1>0\),
\(M=\max x_i\), \(M_{-i}=\max_{j\ne i}x_j\) (empty maximum taken as
zero), \[
 P(t)=\prod_j(1+tx_j),\qquad P_i(t)=\prod_{j\ne i}(1+tx_j),\qquad
 I_i=\int_0^1 P_i(t)\,dt,\quad J_i(B)=\int_{-1/B}^0P_i(t)\,dt.
\] Use \(J_i(B)=+\infty\) for \(B\le0\). Positive bounds used for
\(J_i\) always cover the other observations. Define \[
 W=1+\sum_i x_i\min(I_i,\lambda J_i(M)),\qquad
 U=\alpha\left(1+\sum_i x_i\min(I_i,\lambda J_i(M_{-i}))\right).
\] Write \(\psi=\min(1,\alpha W)\) and \(S=U-\psi\). In the paper's
notation \(U\) here is the scaled, uncapped leave-one-out wealth,
unrelated to its independent uniform draw. By independence each bet in
\(U\) is independent of its own observation and is nonnegative and
integrable, being bounded by \(I_i\le\prod_{j\ne i}(1+|x_j|)\). Thus
\(\mathbb E U=\alpha\) at mean zero and \(\mathbb E U\le\alpha\) at
nonpositive means.

Here are the needed properties from Proposition 8 and Appendix D, with
direct proofs including the strict inequalities.

\begin{itemize}
\tightlist
\item
  For \(M\le0\), \(U=\psi=\alpha P(1)\in[0,\alpha]\), by integrating
  \(P'=\sum_i x_iP_i\).
\item
  For \(M>0\), \(0\le W\le1+\lambda\), and for any maximizer \(j\), \[
   \psi=1\ \Longleftrightarrow\ I_j\ge\lambda J_j(M).
   \tag{1}
  \] To see this, put \(J_i=J_i(M)\) and replace \(\lambda\) in \(W\) by
  \(u\ge0\), obtaining a continuous piecewise linear function \(W(u)\).
  The positive ratios \(r_i=I_i/J_i\) are nonincreasing in \(x_i\)
  across the sample. Indeed deleting a larger observation gives the
  smaller product on \((0,1)\) and the larger product on \((-1/M,0)\).
  We have \(\sum x_iJ_i=1-P(-1/M)=1\). Away from the knots \(r_i\), the
  derivative of \(W(u)\) is \(\sum_{r_i>u}x_iJ_i\). It starts at 1 and
  cannot become positive again after becoming negative, since terms
  leave in descending order of \(x_i\), so all positive terms leave
  before any negative ones. The minimum is at an endpoint, either \(1\)
  or the eventual value \(P(1)\ge0\). The derivative of \(1+u-W(u)\) is
  \(\sum_{r_i\le u}x_iJ_i\). It is zero before the first knot and
  strictly positive afterwards. Indeed, after the first knot the sum
  includes a positive maximum, and if any negative term is included the
  omitted terms are nonpositive, making the sum at least 1. The gap
  starts at zero, proving the bound and (1), including equality at the
  first knot. Hence \(\psi=\alpha W\).
\item
  \(S\ge0\), and \(S>0\) holds exactly when the maximum is unique,
  positive, and \(I_j>\lambda J_j(M)\) at that maximum. Only its bet can
  change on using \(M_{-j}\), and \(J_j(M_{-j})>J_j(M)\) by positivity
  on the added interval or the infinity convention. In particular
  \(\psi=\min(1,U)\).
\item
  The event \(\psi=1\) is upward closed. Sort both samples. Increasing
  entries increases the integral \(I_j\) for the last slot and decreases
  \(J_j(M)\), since its interval shrinks and the remaining factors
  decrease there.
\item
  If a sample contains \(-1\) and \(\psi>0\), changing one such slot
  \(i\) to \(B>0\) at least as large as every entry forces \(\psi=1\).
  In fact \(M>0\), and \(I_i>\lambda J_i(M)\) since otherwise \(r_i\),
  the largest ratio, is at most \(\lambda\), so \(W=P(1)=0\). Now
  \(J_i(B)\le J_i(M)\), and (1) applies after replacement.
\end{itemize}

\section{2. A rational
counterexample}\label{a-rational-counterexample}

Take \(n=5,\alpha=1/100\), \(H=100\), and pairs \(A=(0,0)\),
\(B=(-1,11/4)\). Each row denotes all permutations of a sample with the
displayed pairs and the single entry \(H\). The integrals are for the
slot holding \(H\).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1579}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2105}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2105}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Pairs
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(I_H\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(\lambda J_H(H)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(\psi\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(U\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
AA & 1 & \(\frac{99}{100}\) & 1 & \(\frac{101}{100}\) \\
AB & \(\frac{23}{24}\) & \(\frac{3924987}{4000000}\) &
\(\frac{11725039}{12000000}\) & \(\frac{11725039}{12000000}\) \\
BB & \(\frac{167}{160}\) & \(\frac{778077567729}{800000000000}\) & 1 &
\(\frac{856922432271}{800000000000}\) \\
\end{longtable}

These values follow by expanding the products and integrating each
power; two independent exact rational calculations checked every row.
Increase rejection by \(1/1000\) on AB alone. The result stays in
\([0,1]\). If the single-observation masses of \(H,0,-1,11/4\) are
\(h,z,m,c\), the row probabilities are \[
 p_{AA}=5hz^4,\qquad p_{AB}=60hz^2mc,\qquad p_{BB}=30hm^2c^2.
\] The total mass of the four atoms need not equal one. For any i.i.d.
law, \[
 \mathbb E S\ge(p_{AA}+p_{BB})/100
 \ge 2\sqrt{150}\,hz^2mc/100 \ge p_{AB}/1000 .
\] Thus the new test has level \(\alpha\). Uniform mass on the four
atoms has positive mean and gives a strict gain
\(60/(1000\cdot4^5)=3/51200\). This already disproves universal
admissibility.

\section{\texorpdfstring{3. A pointwise improvement at every level
for
\(n\ge5\)}{3. A pointwise improvement at every level for n >= 5}}\label{a-pointwise-improvement-at-every-level-for-nge5}

We construct three sample types with the same strict signs as above.
Every sample has one \(H>0\), followed by \(n-5\) zeroes and two pairs
of negative observations in \((-1,0)\). Put \(p=H/(1+H)\), \(s=p(1-t)\).
A root \(-r<0\) in the \(s\) variable corresponds to an observation
\(x=-p/(p+r)\), since \(1+tx=(s+r)/(p+r)\). A pair will thus correspond
to a monic quadratic with two negative roots. For \(F\) the product of
the two quadratics, the sign of \(I_H-\lambda J_H(H)\) equals the sign
of \[
 D_p(F)=\int_0^p F(s)\,ds-(1-\alpha)\int_0^1 F(s)\,ds.
\] Indeed the two transformed ranges are \([0,p]\) and \([p,1]\), and
the multiplier on \(D_p\) is \(1/(\alpha p\prod_r(p+r))>0\).

First take \(P_0(s)=s^2\), \(q=(1-\alpha)^{1/5}\in(0,1)\). Then
\(D_q(P_0^2)=0\). With \(d_k=D_q(s^k)=(q^{k+1}-q^5)/(k+1)\) we have
\(d_2>0\). For \(V_0=s-d_3/d_2=s-3q/[4(1+q)]\), \[
 D_q(P_0V_0)=0,\qquad
 D_q(V_0^2)=\frac{q^3(1-q)(7q^2-4q+7)}{48(1+q)}>0.
\] The last equality follows by inserting
\(d_2-2(d_3/d_2)d_1+(d_3/d_2)^2d_0\). The quadratic in the numerator has
negative discriminant and positive leading coefficient.

For \(e>0\) put \(P_e=(s+e)(s+2e)\). There is a unique \(p_e\in(0,1)\)
with \(D_{p_e}(P_e^2)=0\), by strict increase in the integration limit
and opposite endpoint signs. As \(e\downarrow0\), \(p_e\to q\) since
every subsequential limit solves the unique limiting equation. For
sufficiently small \(e\), \(D_{p_e}(P_e)>0\). Fix such an \(e\) small
enough that \[
 V_e=s-\frac{D_{p_e}(sP_e)}{D_{p_e}(P_e)},\qquad
 D_{p_e}(P_e V_e)=0,\qquad C=D_{p_e}(V_e^2)>0 .
\] This is possible by continuity at \(e=0\). Both \(Q_+=P_e+\tau V_e\)
and \(Q_-=P_e-\tau V_e\) have two distinct strictly negative roots for
sufficiently small \(\tau>0\). Indeed their linear and constant
coefficients and discriminants remain strictly positive. With \(p=p_e\)
we get \[
 D_p(Q_+^2)=D_p(Q_-^2)=\tau^2 C,\qquad D_p(Q_+Q_-)=-\tau^2 C.
\] Set \(H=p/(1-p)\). Let \(A,B\) be the two observation pairs obtained
from \(Q_+,Q_-\). The maximum is unique in each template. By Section 1
we have \(S>0\) on AA and BB and \(1-\psi>0\) on AB.

To obtain a strict gain on an open set, write \(y_{KL}\) for the
template with pairs \(K,L\in\{A,B\}\). For \(\delta>0\) put
\(f_y(x)=(1-|x-y|/\delta)_+\). Define \(T_{KL}\) as the average over all
\(n!\) permutations \(\pi\) of \[
 \prod_{j=1}^n f_{(y_{KL})_j}(x_{\pi(j)}).
\] These functions lie in \([0,1]\). The quantities \(S,\psi\) are
continuous near the templates. For the only potentially problematic
term, if \(M_{-H}=b\downarrow0\) through positive values, then
\(J_H(b)\ge 2^{-n}/b\) by integrating over \([-1/(2b),0]\), since each
of the \(n-1\) factors there is at least \(1/2\). Hence the minimum in
that bet locally reduces to the finite \(I_H\). Choose \(d>0\) below the
three strict margins and choose the common width \(\delta\) sufficiently
small, in particular with \(\delta<\min(H,1+\min(A_1,A_2,B_1,B_2))\).
The neighborhoods are then contained in \((-1,\infty)^n\) and exclude
the all-zero tuple. Then \(S\ge d\) wherever \(T_{AA}\) or \(T_{BB}\) is positive,
and \(1-\psi\ge d\) wherever \(T_{AB}\) is positive. In particular
\(S\ge d(T_{AA}+T_{BB})/2\).

Under \textbf{every i.i.d. law} the expectation of each product factors
into a common nonnegative factor for the maximum slot and padding, times
one factor for each pair, regardless of permutation. Thus \[
 \mathbb E T_{AB}=\sqrt{\mathbb E T_{AA}\,\mathbb E T_{BB}}
 \ \le\ (\mathbb E T_{AA}+\mathbb E T_{BB})/2 .
\] Consequently \(\phi=\psi+dT_{AB}\) is a valid randomized test,
\(\mathbb E\phi\le\mathbb E U\) under every i.i.d. law, and
\(\phi>\psi\) in an open neighborhood of the mixed template. For
instance \(X=-1+Y\) with \(Y\) exponential of mean \(1+\theta\) has mean
\(\theta>0\) and positive density on \((-1,\infty)\), so the gain is
strict at every prescribed positive mean for some law. Multiplying \(X\)
by \(a\) restores the original scale (use \(\theta/a\) for a desired
original mean \(\theta\)).

\section{\texorpdfstring{4. The first check at
\(n=2\)}{4. The first check at n=2}}\label{the-first-check-at-n2}

Average a proposed competitor over permutations, which preserves all
i.i.d. expectations. Write \(h\) for its symmetric rejection probability
minus \(\psi\), and \(H(F)=\mathbb E_{F^n}h\). Power dominance even at a
single fixed mean \(\theta>0\) implies \(H(F)\ge0\) for every law of
mean \(m<\theta\). Indeed, mix it with probability \(\varepsilon\) of
the atom \(m+(\theta-m)/\varepsilon\). The new mean is \(\theta\), and
the probability of altering any of the \(n\) entries is at most
\(n\varepsilon\). Boundedness of \(h\) permits passage to the limit. On
the null we have in addition \(H(F)\le\mathbb E_{F^n} S\).

For \(n=2\) and masses \(p,q,r\) on \(t_1<t_2<t_3\), write
\(h_{ij}=h(t_i,t_j)\) and similarly for \(S\). Then \[
 H(F)=p^2h_{11}+q^2h_{22}+r^2h_{33}
       +2pqh_{12}+2prh_{13}+2qrh_{23}.
\] At mean zero this lies between zero and
\(2(pq S_{12}+pr S_{13}+qr S_{23})\) because \(S_{ii}=0\). Thus a
perturbation must satisfy the lower inequality even for negative means
by the rare-large-atom check. For \(t_1=-1,t_2=y,t_3=B>0\), if
\(\psi(y,B)<1\) there is no positive \(S\) on any of the nine ordered
pairs. A unique positive maximum can be raised to \(B\) and its
companion to \(y\), which would preserve saturation. On this support the
null quadratic must vanish. The binomial comparison below first forces
the coefficients with no \(y\) to vanish, then those with one \(y\),
then the last coefficient. The same reasoning handles repeated endpoints
and larger supports through size four.

\section{\texorpdfstring{5. Admissibility for
\(1\le n\le4\)}{5. Admissibility for 1 <= n <= 4}}\label{admissibility-for-1le-nle4}

Take \(h\) as above and assume the level constraint and power dominance
at a fixed mean \(\theta>0\). All comparisons below are with i.i.d.
observations. We first force \(h(c)=0\) at every tuple \(c\) with
\(\psi(c)<1\).

\subsection{5.1. Choosing the support and the
exponents}\label{choosing-the-support-and-the-exponents}

For such a target \(c\), choose a support consisting of the endpoints
\(-1,B\) with \(B>0\) and the distinct interior values \(z_1<\dots<z_l\)
of the target. Use cost zero for both endpoints and strictly positive
integer costs \(w_i\) for \(z_i\). Tuple cost is additive. We will
ensure that

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  all interior multiplicity vectors \(r=(r_1,\ldots,r_l)\) with
  \(\sum r_i\le n\) have distinct costs \(w\cdot r\), and
\item
  every tuple on the support with cost at most
  \(C=\operatorname{cost}(c)\) has \(S=0\).
\end{enumerate}

If \(c\) has no positive entry take \(0<B<\lambda\). Any unique positive
maximum must then be \(B\) with only nonpositive companions. Its \(I\)
is at most 1 and \(J(B)\ge1/B\). Thus no tuple has \(S>0\), and any
separating costs work.

Otherwise take \(B=\max c\). Keep one \(B\) and replace all other copies
of \(B\) by \(-1\). Sort the remaining \(m=n-1\le3\) entries as \(u\).
The interior values \(z_1,\ldots,z_l\) and their multiplicities in \(c\)
are unchanged. Then \(\psi(B,u)<1\) by upward closure and \(\operatorname{cost}(u)=C\).
Use preliminary weights so that every sorted length-\(m\) list \(v\)
from \(\{-1,z_1,\ldots,z_l\}\) with cost at most \(C\) is coordinatewise
at most \(u\).

If \(u\) is empty or constant this is automatic, so use 1 for any
interior value. In the other cases use this table. Letters denote
distinct values in increasing order. If the smallest is \(-1\) replace
its listed weight by zero. The upper bound in the third column remains
valid.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2308}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2308}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.3077}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2308}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\(u\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
preliminary weights on distinct values
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
upper bound on \(C\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
why a violating list costs more
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(x,y\) & 1,2 & 3 & two \(y\)'s cost 4 \\
\(x,x,y\) & 1,3 & 5 & at least two \(y\)'s cost at least 6 \\
\(x,y,y\) & 1,2 & 5 & three \(y\)'s cost 6 \\
\(x,y,z\) & 1,4,6 & 11 & three entries at least \(y\) or two \(z\)'s
cost at least 12 \\
\end{longtable}

These are all nonconstant patterns for \(m\le3\). To separate costs, for
preliminary interior weights \(v_i\) replace them by \[
 w_i=(n+1)^l v_i+(n+1)^{i-1}\quad (1\le i\le l).
\] For every vector in question the second terms sum with multiplicities
to a base-\((n+1)\) code strictly below \((n+1)^l\). This preserves all
strict comparisons and gives property 1, also when \(l=0\) since then
there is only one vector.

If a tuple of cost at most \(C\) had \(S>0\), its maximum would be
unique and positive, and \(\psi=1\). Raise that maximum to \(B\). Its
companions cannot include \(B\), and have total cost at most \(C\).
After sorting they are at most \(u\), so upward closure would force
\(\psi(B,u)=1\). This contradiction gives property 2.

\subsection{5.2. Isolating an interior multiplicity
vector}\label{isolating-an-interior-multiplicity-vector}

Suppose \(h(c)\ne0\). Among interior count vectors on this support
having some nonzero \(h\) with some choice of the remaining endpoints,
choose the vector \(r\) of smallest cost \(e=w\cdot r\le C\). It is
unique by property 1. Let \(N=n-\sum r_i\) and \(h_r(k)\) be the value
with these interior counts, \(k\) copies of \(B\), and \(N-k\) copies of
\(-1\). Use the analogous notation \(\psi_r(k)\).

Fix \(0<\nu<\min(B,\theta)\). For each \(\mu\in\{0,\nu\}\) give \(z_i\)
probability \(\varepsilon^{w_i}\), and give \(B\) probability \[
 p_{\mu,\varepsilon}=\frac{1+\mu-\sum_i (1+z_i)\varepsilon^{w_i}}{1+B},
\] with the rest assigned to \(-1\). This is a law
\(F_{\mu,\varepsilon}\) of mean \(\mu\) for all sufficiently small
positive \(\varepsilon\). Both endpoint probabilities tend to strictly
positive limits. Put \(p_\mu=(1+\mu)/(1+B)\) and let \(b_\mu(k)\) be the
\(\operatorname{Bin}(N,p_\mu)\) mass at \(k\). By the finite multinomial
expansion, \[
 \lim_{\varepsilon\downarrow0}\varepsilon^{-e} H(F_{\mu,\varepsilon})
 =\frac{n!}{N!\prod_i r_i!}\sum_{k=0}^N b_\mu(k)h_r(k).
\] Indeed all lower-cost coefficients vanish, the vector at cost \(e\)
is unique, and every higher-cost term vanishes in the limit. For the
null the identical expansion for \(S\) has limit zero by property 2.
Thus the level constraint and the power comparison of Section 4 give \[
 \sum b_0(k)h_r(k)\le0,\qquad \sum b_\nu(k)h_r(k)\ge0 .
\]

\subsection{5.3. The binomial
comparison}\label{the-binomial-comparison}

By the endpoint replacement property, \(\psi_r(k)>0\) for \(k<N\)
implies \(\psi_r(k+1)=1\). Take \(k_*\) the first \(k\) with
\(\psi_r(k)>0\), or \(N\) if none. Then \(h_r(k)\ge0\) below \(k_*\) and
\(h_r(k)\le0\) above \(k_*\), since both tests take values in \([0,1]\).
The likelihood ratio \(L(k)=b_\nu(k)/b_0(k)>0\) is strictly increasing
for \(N>0\), so \[
 0\le\sum_{k=0}^N b_0(k)[L(k)-L(k_*)]h_r(k)\le0 .
\] Every off-threshold term is nonpositive and must vanish, forcing
\(h_r(k)=0\) there. The two expectation inequalities then force
\(h_r(k_*)=0\), also when \(N=0\). This contradicts the choice of \(r\).

We now have \(h=0\) wherever \(\psi<1\), and \(h\le0\) everywhere else.
Any given tuple has positive probability under some finite-support
i.i.d. law of mean \(\theta\). For example give its distinct entries
sufficiently small positive masses and split the rest between \(-1\) and
a fixed number above \(\theta\) and all entries to obtain the required
mean. A negative value of \(h\) would contradict power dominance under
that law. Hence \(h=0\) pointwise. Permutation averaging preserves
i.i.d. power, completing the proof.

The change at five observations has a concrete cause. With four
companions the mixed pair pattern has the average multiplicity vector of
two pure patterns. Additive costs cannot strictly separate it from both.
The construction in Section 3 shows that the strict inequalities for
actual ZD-rand samples realize this obstruction at every level.

\section{6. Exact scope witness and verification
limits}\label{exact-scope-witness-and-verification-limits}

The improvement in Section 2 need not be valid for independent
observations with different marginals. In its normalized case \(n=5\),
\(\alpha=1/100\), let \(X_1,X_4\) independently take value 100 with
probability \(1/101\) and \(-1\) otherwise. Let \(X_2=X_3=0\), and
independently let \(X_5=11/4\) with probability \(4/15\) and \(-1\)
otherwise. All five variables are independent, and each has mean zero.
On all eight outcomes \(S=0\). The mixed (AB) orbit occurs with
probability \(160/30603\), so the modification from Section 2 has
rejection probability \[\frac1{100}+\frac4{765075}>\frac1{100}.\] This
exact countercheck was supplied by the separate AI-assisted mathematical
review; it is not an i.i.d. counterexample. It confirms that the
paired-product identity uses identical distributions essentially. The all-zero law has
\(U=\psi=\alpha\) and no modification in either large-size construction
(the open neighborhoods may be chosen with positive maximum separated
from zero). Thus level is attained, not equality on every mean-zero law.

Separate AI-assisted mathematical review derived the key inequalities
independently, including a weighted covariance identity for the bounds
in Section 1, a second small-companion weight choice, the polynomial
tangent sign and local continuity of the tents. Two independent
integration methods reproduce the rational counterexample table.
Exact rational checks covered 21,267 sample/level combinations,
56 target-rank patterns, 688 leading coefficients, 16,175 threshold sign
cases, eight extreme or intermediate levels and 672 box vertices.
These finite diagnostics supplement the analytic arguments; the proofs
and worked counterexamples above do not depend on access to the
computational scripts. No computational supplement is included with
this paper, and the proofs have not been formalized in a proof assistant.

This conclusion is for a fixed level \(\alpha\), not a single monotone
family of p-values. No claim is made about the largest possible power
gain, practical size of the neighborhoods, independent distinct
marginals, or moment bounds above the first. The small-size pointwise
conclusion is for the symmetrized test, not necessarily its
unsymmetrized rejection probability. The proof covers ties, equality of
integrals, empty companions and no endpoint slots.

Zhu and Duchi {[}2, Proposition 4.1, Section 6{]} develop a
finite-sample deterministic test with asymptotic optimality results.
Orabona {[}1, Section 3{]} attributes the bounded-support exact-size
characterization to Hoeffding {[}3{]}; we use this account for the
historical attribution, not the 1977 paper as a proof dependency. In the bounded
mean model, Clerico {[}4, Section 6.2{]} shows that, for multiple draws
on a finite observation space with at least three possible values,
imposing i.i.d. sampling enlarges the e-variable class while exact
coin-betting e-variables remain maximal (the binary case has coinciding
hypotheses). His two-draw, three-point example has a
square-root constraint relating mixed and pure terms. This is a
conceptual antecedent to the paired-product method above, but involves
e-variables rather than clipped fixed-level randomized ZD-rand tests
and their power comparisons.

Larsson, Ramdas and Ruf {[}5, Corollary 3.5{]} give a representation of
admissible level tests under generated constraints in their quasi-sure
comparison setting for finitely generated hypotheses; they separately identify the characterization of
i.i.d. product e-variables as open (p.~31). Taking the convex hull of
the i.i.d. null does not change the supremum of a linear expectation
over that null. The relevant distinction here is between that hull
and other joint-law constraint classes, not merely nonconvexity:
for \(n\ge2\), mixtures of common-marginal product laws are exchangeable
and do not include all joint laws with mean-zero marginals, for example independent
nonidentically distributed laws. The generated-constraint result does
not supply a reduction of the i.i.d. product constraints needed here,
nor do our results characterize general i.i.d. product e-variables.

\section*{Use of AI tools}
I designed the AI orchestration, including the instructions and verification
steps used throughout the research. OpenAI's GPT developed the mathematical
arguments and exact numerical examples. Separate AI-assisted reviewers
derived independent checks of the proofs and supplied the distinct-marginal
counterexample in Section 6. Google's Gemini reviewed the revised manuscript,
including the mathematical proofs and numerical examples. I personally read
and understood the mathematical arguments and conclusions of the paper.

\section{References}\label{references}
\begingroup\raggedright

{[}1{]} Francesco Orabona.
\emph{Leave-One-Out Testing by Betting}.
arXiv preprint, 24 December 2026,
\href{https://arxiv.org/abs/2612.40567v1}{arXiv:2612.40567v1}.
Section 3, p.~4; equations (12)--(13), p.~8; equation (17) and
Proposition 8, pp.~10--11; Theorem 11 and following paragraph,
p.~12; Section 10, p.~15; Appendices C--D.

{[}2{]} Yifan Zhu and John C. Duchi.
\emph{Finite-sample nonparametric mean tests: Leave-one-out duality
and asymptotic optimality}.
arXiv preprint, 4 September 2026,
\href{https://arxiv.org/abs/2609.05360v1}{arXiv:2609.05360v1}.
Proposition 4.1 and Section 6.

{[}3{]} Wassily Hoeffding.
\emph{Some Incomplete and Boundedly Complete Families of Distributions}.
The Annals of Statistics, 5(2):278--291, 1977.
\href{https://doi.org/10.1214/aos/1176343795}{doi:10.1214/aos/1176343795}.

{[}4{]} Eugenio Clerico.
\emph{On the optimality of coin-betting for mean estimation}.
arXiv preprint, 3 December 2024, revised 4 August 2025,
\href{https://arxiv.org/abs/2412.02640v4}{arXiv:2412.02640v4}.
Section 6.2.

{[}5{]} Martin Larsson, Aaditya Ramdas and Johannes Ruf.
\emph{Testing hypotheses generated by constraints}.
arXiv preprint, 3 April 2025, revised 5 February 2026,
\href{https://arxiv.org/abs/2504.02974v5}{arXiv:2504.02974v5}.
Corollary 3.5 and p.~31.

\endgroup

\end{document}